\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}

\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle #1|}

\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\gl}{\gamma_L}
\allowdisplaybreaks
\hypersetup{colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,pdfauthor={Akram Younso (project director) and OpenAI Codex},pdftitle={Frustration-Free Counterexamples to Two Periodic Spectral Gap Conjectures}}
\title{Frustration-Free Counterexamples to Two Periodic Spectral Gap Conjectures}
\author{Akram Younso\\{\small Project director and contact}\\
{\small\href{mailto:AkramYounso@protonmail.com}{AkramYounso@protonmail.com}}}
\date{\small OpenAI Codex agents developed the mathematics and prepared the manuscript.}
\begin{document}
\maketitle
\begin{abstract}
We construct a two-dimensional translation-invariant frustration-free
interaction whose periodic gap is of order $(\log L)^{-2}$ although
the spectrum becomes dense in $[0,2]$ in every momentum sector.
A second example has strictly positive splitting of a collapsing band
separated from the rest of the spectrum along prime side lengths
and along suitable composite sizes.
These constructions disprove two conjectures of Masaoka,
Soejima and Watanabe in their finite-volume formulation.
More generally, on a fixed interval every limit of a computable
rational sequence occurs as a limiting periodic gap. A single model
can approach zero with no computable modulus. The interactions are
translates of one rational stoquastic projection, with the same
unique product vacuum at every size. Two ingredients are a divisor
formula for energies and an interval covering property of scalar
Schur complements.
\end{abstract}

\section{Finite systems and statements}
On $\Lambda_L=(\Z/L\Z)^2$ put a fixed finite-dimensional spin at each site.
The interactions in this paper have the form
\[
 H_L=\sum_{v\in\Lambda_L}\tau_v Q,\qquad Q^*=Q=Q^2.
\]
Here $\tau_v$ translates a fixed finite support, $Q$ is real rational
with nonpositive off-diagonal entries in the product basis, and the
all-blank vector is the unique zero state up to scalars. Each term
annihilates it. As usual we take $L$ large enough for the local
neighborhood to embed. Write $0=E_1<E_2\le\cdots$ with multiplicities
and $\gl=E_2$.

\begin{theorem}\label{examples}
The following two interactions exist.
\begin{enumerate}
\item At all sufficiently large integer sizes,
\[
 \gl=1-\cos\frac{\pi}{2(1+\floor{\log_2 L})}.
\]
Every lattice momentum sector has this minimum above the vacuum
and a set of positive eigenvalues becoming dense in $[0,2]$,
uniformly over the momenta.
\item Along the sequence of prime $L$ there are integers $D_L\ge2$ with
\[
 0<E_{D_L}\le16^{-(L-1)},\qquad
 \lim_{L\to\infty}(E_{D_L+1}-E_{D_L})=9/17 .
\]
\end{enumerate}
\end{theorem}

In \cite[Sec.~II]{msw} the thermodynamic limit is taken along a
sequence. A system is gapped if some band of the first $D_L$
levels collapses onto $E_1$ and the next spacing has a nonzero
limit. The definition permits $D_L$ to vary. The second example
disagrees with Conjecture~1 under exactly these conventions.
We do not claim a bounded $D_L$ on tori. In the first example no
such band can exist by density. For any proposed gapless momentum
$k_0$, take lattice momenta at distance $O(L^{-1})$ from it, even
requiring them to be distinct from $k_0$. Every normalized state
orthogonal to the ground state has energy at least $\gl\gg L^{-2}$.
This contradicts the uniform finite-size estimate in
\cite[Conjecture~2, Eq.~(4)]{msw}. The limiting lower edge itself
is zero everywhere. The example uses large local dimension and does
not affect the spin-$1/2$ nearest-neighbor theorem in that paper.

\paragraph{Composite sizes.}
The second construction also gives a collapsing band with limiting
spacing $9/17$ along every sequence with least prime factor
$P(L)$ satisfying $L^2 16^{1-P(L)}\to0$. This includes all fixed
powers of growing primes. Indeed each permitted divisor $W$ is
at least $P(L)$, since $W=1$ is forbidden. By the path calculation
in the proof of Theorem~\ref{examples}, in every legal active
sector its unique lowest level costs at most
$(L/W)^2 16^{1-W}\le L^2 16^{1-P(L)}$.
Exciting any square costs a total energy at least $9/17$ by
interlacing, and violations cost at least one. The sector $W=L$
supplies an excited level tending to $9/17$. Thus counting one
lowest level per legal active labeling together with the vacuum
gives the claimed band. The sharper exponential bound in
Theorem~\ref{examples} concerns prime sizes.

Call a real limit computable if it is the limit of a computable
sequence of rationals, with no speed of convergence required.
Our quantitative result is as follows.
\begin{theorem}\label{limits}
Within $I=[0,1/2000]$, the possible limits of $\gl$ through
all integer $L$ are precisely the limit computable reals.
The possible sets of subsequential limits contained in $I$
are precisely those of computable rational sequences in $I$.
The construction for convergent sequences is uniform in the program.
\end{theorem}
For the assertion about sets we consider gap sequences with all
accumulation points in the indicated interval. The fixed intervals
keep the normalization $Q^2=Q$ throughout.

\begin{theorem}\label{decisions}
In the class above, the existence of an eventual uniform positive
lower bound for $\gl$ is $\Sigma^0_2$-complete. Convergence of
$\gl$ to zero is $\Pi^0_3$-complete. There is a single interaction
for which $\gl\to0$ and no computable $M$ satisfies
$\gl<2^{-j}$ for all $L\ge M(j)$ and all $j\ge1$.
In this example positive spectra become dense in $[0,2]$ in every
momentum sector.
\end{theorem}

The dimension and support are finite for each program and may
depend on it. The undecidability of the spectral gap for general
translation-invariant interactions was established by Cubitt,
P\'erez-Garc\'ia and Wolf \cite{cpw}. Their results include
fixed local dimension and nearest-neighbor interactions. Our
questions concern the actual sequences of periodic finite-size gaps
with a specified, exactly known vacuum. They differ from local
gap criteria that inspect restrictions with open boundaries
\cite{ll}. We distinguish throughout the spectrum on a torus from
the spectrum in the infinite-volume representation of the vacuum.

\section{Programming the size of a square}
All classical conditions below are checks on a fixed finite neighborhood.
Auxiliary tracks are finite alphabets, included in the spin. A mark
on a column is a bit copied vertically, and a row mark is copied
horizontally. The difficulty is to force a mark to occur, even
when the next one is arbitrarily far away.

\begin{lemma}\label{marks}
There are local rules on a square torus whose allowable column
markings are exactly the nonempty subsets of columns.
\end{lemma}
\begin{proof}
We use a multiplication rule of the kind used in aperiodic tilings
\cite{culik}, allowing a reset before a mark.
Each row $j$ has a constant pair $(a_j,b_j)$ equal to $(2,1)$ or
$(1,3)$. Use digits $d_{ij}\in\{1,\ldots,6\}$ and integer carries
$|c_{ij}|\le40$. Unless column $i+1$ is marked, impose
\[
 a_j d_{ij}-b_j d_{i,j+1}=c_{i+1,j}-c_{ij}.
\]
With no marks the positive row sums would be multiplied successively
by $2$ or $1/3$ and return to the start, an impossibility.

Conversely choose $h$ nearest to $L\log_6 2$ and let
$u_j=6^{\{jh/L\}}$, with braces denoting fractional part.
Use $(1,3)$ at a wrap of the fractional part and $(2,1)$ otherwise.
Then $b_j u_{j+1}=a_j u_j e^\delta$ with
$|\delta|\le(\log 6)/(2L)$.
For offset $s$ from the last mark, zero at a mark, put
\[
 d_{ij}=\floor{(s+1)u_j}-\floor{s u_j},\qquad
 c_{ij}=a_j\floor{s u_j}-b_j\floor{s u_{j+1}}.
\]
The differences telescope wherever required. The carries have
absolute value at most
$4+12 L(\exp((\log 6)/(2L))-1)<40$, and the digit bounds hold.
\end{proof}

Use the lemma and its transpose independently. Put a bit on
each northeast diagonal, constant along the diagonal. Set it to one
at every intersection of a marked column and a marked row. Wherever
it is one, require the row and column mark bits to agree. Starting
at an intersection, the distances to the next marks in both
directions must coincide, since otherwise the diagonal reaches
exactly one mark first. This holds for every pair of intervals.
Thus the grid consists of squares of one size $W\mid L$.
Conversely every such grid works by marking just the diagonals through
intersections. We exclude $W=1$ by forbidding adjacent parallel marks.
Any fixed minimum size $W_0\ge2$ can be imposed in the same way.

Index the sites of a square by $(i,j)$ with $0\le i,j<W$, starting
at its southwest intersection. Boundaries are locally recognizable.
Inside each square give row $j$ the little-endian binary expansion
of $j+1$ in $W$ bits. Initialize the first row with a single low bit,
and propagate by addition of one until the last row, then reset.
This uses one carry per cell, initialized to one at the left, with
outgoing carry equal to the product of digit and incoming carry
and new digit equal to their exclusive or. There is no overflow.
Scanning a row with a count of ones capped at two and copying
the result back along that row identifies powers of two. Scans
here and below just store a finite automaton state at each site
and check the initial state, adjacent transitions and final state.

In particular the number of bits below the leading one on the
last row is $t(W)=\floor{\log_2 W}$. They form an initial segment
of length $t(W)$ which can be marked by a scan from the right.
For a more general output, run a deterministic one-tape program,
initialized on the first row. Make one transition into each row
whose number $j+1$ is a power of two greater than one, and copy
the configuration on other steps. This makes exactly $t(W)$
transitions. A usual space-time diagram suffices. A cell of
the new configuration sees its old symbol and those of its two
neighbors, including any head state. The specified initial head,
left boundary convention and deterministic transitions give a
unique diagram. Starting at the left, the head can visit at most
$1+t(W)$ cells. Any fixed initial word can be accommodated by
increasing $W_0$.

The program may prepare a word at the left of a work track and
commit it as its new output, keeping the previous output until then.
An extra track copies the previous output except on a commit, when
it copies the prepared track. A single commit bit is copied along
the whole row and checked at the head. This implements the convention
locally. We use outputs of length at most $W-1$ on the last row,
allowing a spectator cell. One can slow the program by any fixed
factor and increase $W_0$ to ensure this bound. Every finite
computation is eventually seen, and every transition number $t$
large enough is seen at a prime $L$ with $W=L$, by Bertrand's
postulate applied to $2^t$.

\section{A divisor formula for low energies}
At a site the spin is the orthogonal sum of one blank state and,
for each active classical letter, a qubit. Require blank versus active
to agree at neighboring sites. Apply the preceding checks in the
active region. The last row of each legal square has $m$ input
cells at its left end followed by a spectator, $1\le m<W$.
Input cells carry rational parameters $r_i>0$ chosen from a fixed
finite set by their letters. These data are the same in all squares
of a given width. All other qubits are pinned to zero with the
projector $\ket1\bra1$.

We specify one projection per site, controlled by the local classical
letters. If any check centered there fails take the identity. If the
center is blank and its checks pass take zero. Otherwise use the
following rules for the distinguished row, with the pin just described
elsewhere. One may take the identity on inconsistent local types
where the required active neighbors are absent. One may also include
agreement of blank status with the entire fixed neighborhood in the
checks. All choices on such neighborhoods leave the legal sectors
unchanged.
\begin{itemize}
\item At input $i$, numbered $1,\ldots,m$, take the sum of
the indicator of a $01$ pair starting there and the projection
onto $(r_i\ket0-\ket1)/\sqrt{1+r_i^2}$ at $i$ conditional on
its left and right neighbors being $1,0$, respectively.
For these tests use fixed exterior bits $1$ on the left and $0$
on the right of the input. The two projections have orthogonal
supports since the pair test requires right bit one.
\item At the spectator use the diagonal indicator that its bit
or the last input bit is one.
\end{itemize}
These prescriptions give a rational stoquastic projection in each
local classical block, and hence one such $Q$. No term changes
letters. Every sector with illegal classical data costs at least
one unit of energy, since at least one summand acts as the identity.

In the distinguished block, a permitted flip never changes the
locations of $01$ pairs. A spectator one is also preserved. Outside
the subspace with no such pair and spectator zero, the diagonal
tests alone cost at least one. Inside it write $f_j$ for the
coefficient of $\ket{1^j0^{m-j}}$, $0\le j\le m$. The form is
\begin{equation}\label{path}
 B_{\mathbf r}(f)=
 \sum_{i=1}^{m}\frac{|r_i f_{i-1}-f_i|^2}{1+r_i^2}+|f_m|^2 .
\end{equation}
It is positive definite by backward substitution. Write $\lambda_W$
for its first eigenvalue with the word prescribed at width $W$.

\begin{proposition}\label{divisor}
The vacuum is unique. If $\lambda_L<1$ and the single square of
width $L$ is allowed, then
\begin{equation}\label{div}
 \gl=\min_{\substack{W\mid L\\W\ {\rm allowed}}}
             (L/W)^2\lambda_W .
\end{equation}
Each eigenvalue of \eqref{path} at $W=L$ occurs at every momentum.
In the infinite-volume representation generated by the blank product
state the gap is at least one.
\end{proposition}
\begin{proof}
In a legal active sector the squares are independent tensor factors.
A sector costing less than one can use only legal path states and
zeroes on the pins. Conversely a product of path ground states
has energy $(L/W)^2\lambda_W$. The lemma on marks realizes every
allowed divisor. The all-blank sector is one-dimensional and
all other sectors have positive energy. With just one square, its
unique intersection distinguishes all $L^2$ translates. Translates
of a normalized path eigenstate lie in mutually orthogonal classical
blocks. The Fourier sums therefore give every lattice momentum.

In the blank product representation finite deviations span a dense
subspace. They split into finite-dimensional reducing blocks indexed
by classical configurations with finitely many active sites. Any
nonempty such set has a boundary violation, hence energy at least
one. The direct sum of these finite matrices is the generator on
closing the finite-deviation core. No uniqueness of ground states
in other infinite-volume representations is asserted.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{examples}]
For $r_i=1$ the eigenvalues are
\[
 1-\cos\frac{(2a+1)\pi}{2(m+1)},\qquad 0\le a\le m .
\]
Indeed the interior equation has eigenvectors
$f_j=\cos((j+1/2)\theta)$ with exterior values $f_{-1}=f_0$
and $f_{m+1}=-f_m$, giving the displayed angles. Set
$m=t(W)$ using the last-row scan. The least value decreases
with $m$, so $W=L$ minimizes \eqref{div}. The mesh of the
angles goes to zero and Proposition~\ref{divisor} gives the
assertion in all momentum sectors.

For the second model take $m=W-1$ and $r_i=r=1/4$. The trial
vector $f_j=r^j$ gives $0<\lambda_W\le r^{2m}$. Before adding
the last term in \eqref{path} the matrix is $A^*A$, with $A$
the weighted first-difference matrix. The tridiagonal matrix
$AA^*$ has diagonal one and off-diagonal $-r/(1+r^2)$. Its
eigenvalues are
\[
 b_i=1-\frac{2r}{1+r^2}\cos\frac{\pi i}{m+1},\qquad
 1\le i\le m .
\]
Rank-one interlacing puts the second eigenvalue of the pinned
path between $b_1$ and $b_2$ for $m\ge2$. Both tend to $9/17$.
At prime $L$ every legal active labeling has one square of width
$L$. Take $D_L$ to be one plus the number of these labelings.
Each has precisely one level below $9/17$, and the second tends
to $9/17$. Illegal sectors and excitations on other pins cost
at least one. This proves the claimed limits.
\end{proof}

There is a simpler open-chain analogue of the second example
with bounded multiplicity. Give each site one blank or one active
qubit sector, enforce agreement and put the biased path on the
first $L-1$ sites with its spectator at the right boundary.
Use the indicated boundary projections, assigning agreement
violations to the identity as before. This gives $D_L=2$ for
all large $L$, with the same estimates. The end terms use the
open boundaries explicitly.

\section{Convergence, rates and decisions}
For a computable sequence $m_s$ of positive integers, use a program
which computes these integers in turn and commits them in unary.
Start with output one. The last row uses this output length for the
unbiased path. Write $\mu_t$ for the output after $t$ machine
transitions. Apart from an initial delay, each $m_s$ is held for
a finite positive number of transitions. Each is first displayed
at a transition number at least $s$ if indexing starts at one.
Set
\[
 F(m)=1-\cos\frac{\pi}{2(m+1)} .
\]
Then $\lambda_W=F(\mu_{t(W)})$. In particular
\begin{align}
 \inf_{L\ \mathrm{large}}\gl>0 &\quad\Longleftrightarrow\quad
                  (m_s)\text{ is bounded},\label{bounded}\\
 \gl\longrightarrow0 &\quad\Longleftrightarrow\quad
                  m_s\longrightarrow\infty .\label{unbounded}
\end{align}
Indeed a uniform bound on the lengths bounds all terms of
\eqref{div} below. Divergence forces the single-square energy to
zero. The converse in each case uses the prime at every sufficiently
large transition number. Whenever $m_s\to\infty$ the single square
also gives density in $[0,2]$ in all momentum sectors.

\begin{proof}[Proof of Theorem~\ref{decisions}]
We use computable many-one reductions. Spectral comparisons at any
given size are decidable by exact finite-dimensional algebra. The
two upper bounds follow by writing the tests as
\[
 \exists j,N\ \forall L\ge N:\ \gl\ge 2^{-j},\qquad
 \forall j\ \exists N\ \forall L\ge N:\ \gl<2^{-j}.
\]
The class conditions on the local matrix are decidable, and
uniqueness of the specified vacuum at every admissible size is a
universal finite test. Equivalently one can work under this promise.

For a decidable predicate $R(e,i,j,t)$ put
\[
 c(i,s)=\min\big(\{j\le s:\ \forall t\le s,\ R(e,i,j,t)\}
                       \cup\{s+1\}\big).
\]
For fixed $i$ this stabilizes if there is a $j$ working for
all $t$, and tends to infinity otherwise. For a $\Sigma^0_2$
test $\exists j\,\forall t\,R(e,0,j,t)$ use $m_s=1+c(0,s)$
in \eqref{bounded}. This reduction promises either a positive
uniform lower bound or spectral density as above.
For a $\Pi^0_3$ test $\forall i\,\exists j\,\forall t\,R(e,i,j,t)$
use $s\ge1$ and
\[
 m_s=1+\min\big(\{i<s:c(i,s)\ne c(i,s-1)\}\cup\{s\}\big).
\]
If every row stabilizes, then any given finite set of indices
eventually makes no changes. If some row changes infinitely often,
$m_s$ is bounded on an infinite subsequence. Apply \eqref{unbounded}.

Lastly enumerate the halting set by stages with no repetitions.
Take $m_s$ one plus the least index printed at stage $s$,
or $1+s$ if none is printed. These lengths tend to infinity.
For a machine index $i$, effectively choose $j$ so that
$2^{-j}<F(1+i)$. If a modulus $M$ existed, any stage $s$
with $2^s\ge M(j)$, sufficiently large also for the fixed local
rules, would be too late to print $i$. Indeed the corresponding
commit is at a transition $t\ge s$, and at a prime in
$(2^t,2^{t+1})$ the gap is at least $F(1+i)$. A computable
modulus would therefore decide halting. In fact every modulus
computes the halting set, and the halting set can find a modulus
by testing for a later exceptional size.
\end{proof}

\begin{corollary}
For every positive computable nonincreasing rational sequence
$a_L\to0$, a model can have $\gl$ nonincreasing, $\gl\to0$
and $\gl/a_L\to\infty$. The single model with no computable
modulus in Theorem~\ref{decisions} has unbounded $\gl/a_L$
for every such sequence.
\end{corollary}
\begin{proof}
Commit $m=2,3,\ldots$ successively, each time waiting to find
$n$ with $a_n\le m^{-4}$ and making at least $n$ transitions
before the commit. Width $L$ displaying this $m$ has $L\ge n$.
Monotonicity gives $\gl=F(m)$ by \eqref{div}, and
$m^4 F(m)\to\infty$. For the last assertion any finite bound
on the ratio could be rounded up and hard-coded to give a
computable modulus by searching the decreasing sequence.
\end{proof}

\section{Realizing an interval by a finite alphabet}
The unbiased path has only a discrete set of first eigenvalues.
To fill an interval, reverse the path and vary the coefficients.
The relevant approximation is uniform in the target to the extent
of being an effective search. It requires no oracle for convergence.

\begin{lemma}\label{dense}
Finite words with $r_i\in\{1,5/4,10/9,1/16\}$ in \eqref{path}
have first eigenvalues dense in $[0,1/2000]$ in the sense that
every point of this interval is approximable to arbitrary precision.
A word within a prescribed positive rational tolerance of a rational
point can be found effectively.
\end{lemma}
\begin{proof}
Use reversed coordinates $z_{-1}=f_m,z_0=f_{m-1},\ldots,z_n=f_0$,
where $n=m-1$. With $\eta=1/16$ our form becomes
\[
 |z_{-1}|^2+\frac{|z_{-1}-\eta z_0|^2}{1+\eta^2}
 +\sum_{j=0}^{n-1}\frac{|q_j z_j-z_{j+1}|^2}{1+q_j^2},
 \qquad q_j\in\{4/5,9/10,1\}.
\]
Here $r_m=\eta$ and $r_{m-1-j}=1/q_j$ for $0\le j<n$.
Subtract $E$ times
the norm squared. Eliminating $z_{-1}$ gives the positive
contribution $x(E)|z_0|^2$, where
\[
 x(E)=\frac{\eta^2(1-E)}{1+(1+\eta^2)(1-E)} .
\]
Eliminating from the right begins at $y_n=E$ and gives
\[
 y_j=T_{q_j}(y_{j+1}),\qquad
 T_q(y)=E+\frac{q^2 y}{1-(1+q^2)y}.
\]
Here $-y_j$ is the remaining coefficient at site $j$ from the
right including $-E$ there. The final scalar is $x(E)-y_0$.
These formulas follow by completing squares, with positive
pivots whenever the inputs on the right lie below $1/2$.

Fix $0<E\le1/2000$. On $[0,1/125]$ the maps for $q=4/5,9/10$
preserve the interval and have derivatives between $0.64$ and
$0.84$, by substitution. Write $a,b$ for their respective fixed
points. They satisfy
\[
 E<a<b,\qquad
 a\le\frac{E}{1-0.64/(1-1.64/125)}<2.86 E,\qquad
 b\ge E/(1-0.81)>5.26 E.
\]
Both images of $[a,b]$ are contained in it, and together they cover
it since each has length at least $0.64(b-a)$ and the two outer
endpoints are fixed. Every $y\in[a,b]$ can therefore be written
up to error $0.84^N/125$ as a composition of $N$ such maps
applied to $E$. Choose successive preimages in $[a,b]$ and
replace the last preimage by $E$. This always approximates from
below.

Now $a<x(E)<1/125$. If $x(E)>b$, iterate the inverse of $T_1$
until first reaching $[a,b]$. This works because
$T_1(a)=E+a/(1-2a)<4E<b$, and the inverse decreases its argument
by at least $E$ while above $b$. Thus a finite prefix of $T_1$'s
followed by the two contracting maps gives $y_0$ arbitrarily
close to $x(E)$ from below. By monotonicity all intermediate
inputs remain in $[0,1/125]$.

For these words all eliminated pivots are positive and
$0\le x(E)-y_0<\epsilon$. The form minus $E$ is positive
semidefinite. Taking $z_0=1$ and all eliminated variables at
their minimizing values gives a vector of norm at least one with
Rayleigh quotient at most $E+\epsilon$. This proves the claim
for $E>0$. The unbiased paths cover the endpoint zero by a limit.
Exact comparisons with rational endpoints and enumeration of
words give the effective search.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{limits}]
Every finite-size gap is uniformly computable by finite matrix
algebra. Gaps are uniformly bounded in $L$, by changing one blank
spin to an orthogonal letter and counting the terms touching that
site. Thus rational approximations with errors tending to zero,
clipped to $I$, give the necessity assertions whenever all
accumulation points lie in $I$.

Given a computable sequence $u_s\in I$, prepare and commit words
whose first eigenvalues differ from $u_s$ by less than
$2^{-s}/10000$ using Lemma~\ref{dense}. Use any initial word of
energy below one and allow enough width for it. In the single square
the first eigenvalues have exactly the prescribed accumulation set
$K$, even along primes, since each word persists for a finite
positive number of transitions. If $u_s\to u$, then
$\lambda_L\to u$. For $u=0$ the upper bound $\gl\le\lambda_L$
suffices. For $u>0$ the terms of \eqref{div} for proper divisors
with $W$ large are at least $4(u-o(1))$. Bounded $W$ contribute
energies tending to infinity. Thus $\gl\to u$ as well.

For general $K$ we add one optional sector on composite widths
to prevent additional limit points from the multiplicities in
\eqref{div}. A constant letter selects the sector across the torus.
In the new sector require a second square grid refining the first.
Its row and column marks include all original marks, adjacent
parallel marks are forbidden, and each original interval must have
an interior mark, checked by a scan. The same diagonal rule forces
the refined spacing $d$ to be common. The refinement exists
exactly when $d\mid W$ for some $1<d<W$. Use the original
squares for the paths. The spectral minimum is now taken over
the available sectors as well as divisors.

Let $\alpha=\min K$. If $\alpha=0$, use $m=W-1$ and the
unbiased path in the additional sector. For composite $L$ this
makes $\gl\to0$, while the prime sizes retain exactly $K$ as
their accumulation set. If $\alpha>0$, fix a rational
$\alpha<c<4\alpha$. In the additional sector repeat the word
construction on the infinite subsequence of $u_s$ satisfying
$u_s<c$. Its accumulation points belong to $K$ and are at most
$c$. Both sectors at large widths have energies at least
$\alpha-o(1)$ per square. At composite sizes the new sector
at $W=L$ therefore beats every proper divisor eventually. Any
minimum at $W=L$ is an actual value in one of the two sequences,
and primes again give all of $K$. This last argument is existential.
It need not decide whether $\alpha=0$ or extract $c$ from an
arbitrary program.
\end{proof}

For example, with $A$ the halting set on indices $i\ge0$, the number
\[
 \frac{1}{2500}+\frac1{10000}\sum_{i\in A}2\cdot 3^{-i-1}
\]
is a possible strictly positive limiting gap. Its separated ternary
digits recover $A$, and finite enumerations approximate it from
below. All couplings are rational. A single infinite-volume vacuum
representation in these examples has a uniform gap of at least one.
The noncomputability concerns the changing periodic systems, whose
low-energy vectors can differ from the vacuum at every site.

\section*{Research support}
We welcome support from AI research laboratories for model access
and computing time to extend this research and its formal verification.

\end{document}